\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{amssymb,mathtools}
\usepackage{lmodern,microtype}
\calclayout
\usepackage{xcolor}
\definecolor{ink}{HTML}{000000}
\usepackage[colorlinks=true,allcolors=ink,pdfauthor={Daniel Kmita and Carlos Lizama}]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
  \pdfglyphtounicode{vextenddouble}{2016}
\fi
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\hypersetup{
  pdftitle={Norm-attaining operators of rank two and Lindenstrauss property B for real planes},
  pdfkeywords={norm-attaining operators, Lindenstrauss property B, vector measures, heat semigroup}}
\newcommand{\C}{\mathbb C}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\abs}[1]{\left\lvert #1\right\rvert}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\eps}{\varepsilon}
\newcommand{\Var}{\mathrm{var}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}

\title[Norm-attaining operators of rank two]{Norm-attaining operators of rank two and\\
Lindenstrauss property B for real planes}
\author{Daniel Kmita}
\address{Departamento de Matemática, Universidade Federal de Santa Catarina, Florianópolis, Brazil}
\email{danieljkm77@gmail.com}
\author{Carlos Lizama}
\address{Departamento de Matemática y Ciencia de la Computación, Universidad de Santiago de Chile, Santiago, Chile}
\email{carlos.lizama@usach.cl}
\thanks{Daniel Kmita was supported in part by the Coordenação de
Aperfeiçoamento de Pessoal de Nível Superior -- Brasil (CAPES) --
Finance Code~001. Carlos Lizama was supported by ANID, Chile, through
FONDECYT grant~1260057.}
\date{}
\begin{document}
\begin{abstract}
We prove that every real normed plane has Lindenstrauss property~B,
answering a question of Johnson and Wolfe about the Euclidean plane.
In fact, every bounded linear operator of rank at most two from a
nonzero real Banach space into a real normed space is a norm limit
of norm-attaining operators with the same range. The key step is a perturbation
theorem for curves in the dual space. We obtain norm attainment
on a set of parameters of positive length while retaining a quadratic
bound in the tangent direction.
We also show that
$\ell_1^2(\C)$ has property~B. Combining this with a theorem of
Hughes and the classical maximum-norm case, we conclude that
among the complex planes $\ell_p^2(\C)$, $1\le p\le\infty$,
precisely those with $p=1$ or $p=\infty$ have property~B.
\end{abstract}
\maketitle
{\small\noindent\textit{Mathematics Subject Classification 2020.}
Primary 46B20, 47L05. Secondary 46B04, 46G10.\par
\par}

\section{Introduction}

By the Bishop--Phelps theorem \cite{BP61}, the norm-attaining
functionals are dense in the dual of every Banach space. Does the
same hold for pairs of real functionals? With the maximum norm on
$\R^2$ we can approximate each coordinate separately. With the
Euclidean norm, two norm-attaining coordinates may give an operator
that fails to attain its norm. For example, let $T\colon\ell_1(\R)\to
\ell_2^2(\R)$ be given by
\[
 Te_1=(1,0),\qquad Te_2=(0,1),\qquad
 Te_n=(1-1/n)(1,1)\quad(n\ge3).
\]
Its coordinates attain their norms at $e_1$ and $e_2$, respectively.
Yet $\|T\|=\sqrt2$ and $\|Tx\|_2<\sqrt2$ for every unit vector $x$,
since each $\|Te_n\|_2$ is strictly less than $\sqrt2$.

In 1979 Johnson and Wolfe \cite[Section~4, Question~6]{JW} asked
whether every bounded linear operator from a real Banach space into
the Euclidean plane is a norm limit of norm-attaining operators.
We prove that this holds for every norm on the plane.

Let $B_X$ and $S_X$ denote the closed unit ball and unit sphere of $X$.
An operator $T\in\mathcal L(X,Y)$ \emph{attains its norm} if
$\|Tx\|=\|T\|$ for some $x\in S_X$. Following Lindenstrauss
\cite{Lindenstrauss}, we say that $Y$ has \emph{property~B} if these
operators are dense in the space $\mathcal L(X,Y)$ of bounded linear
operators for every nonzero Banach space $X$ over the same field.
Our theorem also settles the real two-dimensional case of Johnson
and Wolfe's question on property~B for finite-dimensional spaces
\cite[Question~5(a)]{JW}.

\begin{theorem}\label{allplanes}
Let $X$ be a nonzero real Banach space and $Y$ a real normed space.
For every $T\in\mathcal L(X,Y)$ of rank at most two and every
$\eps>0$, there exists a norm-attaining $S\in\mathcal L(X,Y)$ with
\[
                       \|S-T\|<\eps,\qquad S(X)=T(X).
\]
In particular, every real normed plane has property B.
\end{theorem}

Kadets, López, Martín and Werner \cite[Problems~13.1 and~13.22]{K}
asked whether a norm-attaining operator of rank two always exists
when the dimensions permit it, and whether every finite-rank operator
can be approximated by norm-attaining operators of finite rank.
Over the reals we answer the second question up to rank two.
In fact, we preserve the range of the given operator.
For the first question we obtain the following consequence.

\begin{corollary}\label{exist}
If $X$ is a real Banach space and $Y$ is a real normed space, each
of dimension at least two, then there is a norm-attaining operator of
rank two from $X$ to $Y$.
\end{corollary}

Why is the disc harder to treat than the square? For a polygonal
unit ball, one supporting functional for each pair of opposite sides
suffices to determine the norm. At the midpoint of a side the
corresponding functional strictly dominates all the others in
absolute value. This separation gives property~$\beta$, which
implies property~B by a theorem of Lindenstrauss
\cite[Proposition~3]{Lindenstrauss}. Acosta, Aguirre and Payá
\cite[Theorem~2 and Example~5]{AAP} extended this approach to
certain nonpolyhedral spaces by introducing property quasi-$\beta$.
On the circle the gap disappears, since supporting directions
accumulate at every point. In infinite dimensions strict convexity
even rules out property~B. Gowers \cite[Appendix]{Gowers} proved
this for $\ell_p$, $1<p<\infty$, and Acosta \cite{Acosta}
established the general result.

A different approach is to impose conditions on the domain.
By Bourgain's theorem \cite{Bourgain}, the Radon--Nikodým property
of $X$ ensures density for every Banach range space. To approximate
finite-rank operators by norm-attaining operators of finite rank,
it suffices that $X^*$ contain a dense linear subspace of
norm-attaining functionals \cite[Corollary~13.25]{K}. The distinction
between finite rank and compactness already matters for subspaces
of $c_0$. In the proof of \cite[Theorem~1]{Mcompact}, Martín
constructed a compact operator from a closed subspace of $c_0$ into
a strictly convex space. The operator lies at positive distance
from all norm-attaining operators. Hughes \cite{Hc} proved the finite-rank
approximation result for every closed real subspace of $c_0(\Gamma)$
with the inherited norm.

Renorming $c_0$ can rule out the linear subspace criterion entirely.
Martín \cite[Theorem~1]{Martin} constructed an equivalent real norm
on $c_0$ such that, in each plane of the dual, the norm-attaining
functionals lie in the union of two lines. On this space $X$, Han,
Martín and Rodríguez-Vidanes \cite[Theorems~6.1 and~6.17]{HMR}
obtained norm-attaining operators of every admissible finite rank.
They also showed that every operator from $X$ to $\ell_2^k(\R)$
is a norm limit of products $B_jA_j$, where $A_j$ attains its norm
and $B_j$ is an invertible change of coordinates on $\ell_2^k(\R)$.
Such a change of coordinates need not preserve norm attainment.
For $k=2$ we dispense with the changes of coordinates $B_j$. We prove
density of the norm-attaining operators themselves, for every real
Banach domain and every norm on the plane.

The real Euclidean theorem also has a consequence over the complex
field. As Martín \cite[Sections~1 and~4]{Msurvey} observed, the
complex Bishop--Phelps theorem concerns complex-linear functionals
and leaves the real Euclidean question open. He also recorded the
problem of deciding whether $\ell_1^m(\C)$ has property~B.
Hughes \cite[Corollary~4 and Section~6]{Hcomplex} proved that every
strictly convex complex Banach space of dimension at least two fails
property~B. From the same domain $L^1(\T)/H^1_0$ he constructed
a norm-attaining operator of rank two into $\ell_1^2(\C)$ and left
the density question open. We settle the case $m=2$ for every complex
Banach domain. The key is that the map $(f,g)\mapsto f+\overline g$
identifies the complex problem for the sum norm with the real
Euclidean problem and preserves norm attainment in both directions.
Combining this result with Hughes's theorem and the classical
maximum-norm case, we obtain a complete classification for $\ell_p^2(\C)$,
$1\le p\le\infty$.

\medskip
\noindent\textit{Outline of the proof.}
Let $T=(f,g)$ be a norm-one operator into the real Euclidean plane.
Set $F(t)=f\cos t+g\sin t$ on $\T=\R/(2\pi\mathbb Z)$. Since
$F(t)$ and $F'(t)$ are the rows of $T$ in rotated coordinates, we have
\[
  \|F\|_\infty=1,\qquad
  \|F(t)+sF'(t)\|\le \sqrt{1+s^2}\le 1+s^2/2 .
\]
Even at a maximum of $\|F(t)\|$, the functional $F(t)$ may fail
to attain its norm on $X$. For existence, the criterion of Kadets et al.\
\cite[Corollary~13.47]{K} requires only a norm-attaining $a\in S_{X^*}$
and an independent $d\in X^*$ with $\|a+sd\|\le1+O(s^2)$ near zero.
One can then rescale $d$. To approximate $T$, we must keep both rows
close to the prescribed ones.

We perturb the whole curve, keeping the quadratic coefficient as
close to $1/2$ as we wish. In fact, for every nonzero
$F\in C^2(\T;X^*)$ and every $\eps>0$, we find arbitrarily close
$C^1$ approximations $P$ satisfying
\[
 \|P(t)+sP'(t)\|\le \|P\|_\infty+
 \tfrac12(\|F''\|_\infty+\eps)s^2
 \qquad (t\in\T,\ |s|\le r),
\]
with $r>0$ independent of the approximation accuracy.
On a set of parameters of positive length, $P(t)$ attains
$\|P\|_\infty$ at a unit vector of $X$. We obtain these vectors by
transporting vector measures. A signed Gaussian average with vanishing
second displacement moment gives the tangent estimate.

For the rotated rows, a slight contraction of the tangent
now yields the required norm-attaining operator. To pass to an arbitrary plane norm, we use the idea of
quadratic contact from Hughes
\cite[Propositions~8 and~9, Theorem~10]{Hc}. We apply the Euclidean
theorem after cutting $B_X$ by a single slab. The quadratic
separation at the contact point lets us recover the norm estimate
on the original ball.

\medskip
The paper is organized as follows. In Section~\ref{sec:euclidean}
we introduce the angular parametrization and recall the form of the
Bishop--Phelps theorem we need.
Section~\ref{sec:gaussian} introduces the Gaussian averages and
Section~\ref{sec:optimization} sets up a maximization problem for
vector measures on a cylinder. In Section~\ref{sec:transport} we
use the heat flow to obtain a Bochner density on the central circle.
In Section~\ref{sec:separator} we construct a supporting functional
and derive the tangent estimate. In Section~\ref{sec:recovery} we
prove the perturbation theorem for curves
(Proposition~\ref{ga:curves}) and complete the Euclidean case. Section~\ref{sec:contact} establishes quadratic contact on the
target plane. In Section~\ref{sec:slab} we prove Theorem~\ref{allplanes}
by changing the norm on the domain. Finally, in Section~\ref{sec:complex}
we pass to complex scalars and prove the classification
in Corollary~\ref{complex-p}.

\section{The Euclidean plane}\label{sec:euclidean}
\begin{theorem}\label{ga:main}
Let $X$ be any nonzero real Banach space, $H=\ell_2^2$ over $\R$,
$T:X\to H$ bounded and linear, and $\eps>0$. There exist a bounded
linear operator $S:X\to H$ and a unit vector $x_0\in X$ such that
\[
     \|S-T\|<\eps,\qquad \|Sx_0\|=\|S\|,\qquad S(X)=T(X).
\]
\end{theorem}

\subsection{The scalar input}
We recall the version of the Bishop--Phelps theorem \cite{BP} that
we will use. If $C$ is a nonempty closed bounded convex subset of a
real Banach space $D$, the continuous linear functionals attaining
their supremum on $C$ are norm dense in $D^*$. We include the
argument since the set to which we will apply this fact is a
truncated epigraph.

Given $f\in D^*$ and $a>0$, put
\[
            C_x=\{y\in C:f(y)-f(x)\ge a\|y-x\|\}
             \qquad(x\in C).
\]
Start with $x_1\in C$. Successively choose $x_{j+1}\in C_{x_j}$
with $f(x_{j+1})>\sup_{C_{x_j}}f-2^{-j}$. The triangle inequality
gives $C_{x_{j+1}}\subset C_{x_j}$. The sum of the successive
distances is bounded by $(\sup_C f-f(x_1))/a$, so $x_j$ converges
to some $x\in C$. By closedness $x\in C_{x_j}$ for every $j$, and
$C_x\subset C_{x_j}$. Thus $f(y)\le f(x)$ for $y\in C_x$, by the
choice of the sequence. In particular
\[
                   f(y)-f(x)\le a\|y-x\| \quad(y\in C).
\]
In $D\times\R$ separate the convex set of pairs
$(y-x,f(y)-f(x))$, $y\in C$, from the open cone $t>a\|z\|$.
The first set contains the origin and the second has the origin in
its closure. A nonzero separator nonnegative on the cone has
strictly positive vertical coefficient since the cone projects
onto all of $D$ and is unbounded upwards. Normalize it to
$t-g(z)$. Then $\|g\|\le a$ and $f-g$ attains its supremum at $x$.

\subsection{Angular parametrization and notation}

The zero operator attains its norm. For rank one write $Tx=f(x)y$
with $\|y\|=1$ and approximate $f$ by nonzero norm-attaining
functionals, keeping $y$ fixed. For rank two it suffices to prove density alone. Indeed
surjectivity persists on a two-dimensional subspace on which $T$
is invertible if the perturbation is small. By rescaling suppose
$\|T\|=1$ and write $T=(f,g)$. On $\T=\R/(2\pi\mathbb Z)$ let
\[
          F(t)=f\cos t+g\sin t .
\]
Taking the supremum of $F(t)x$ over $t$ first gives $\|Tx\|_2$.
Hence $\|F\|_\infty=1$ and $F''=-F$. Our first task is to construct a curve $P$ close
to $F$ in $C^1$ with a maximum attained on a vector of $X$ and
a nearly optimal bound along the tangent there.

Throughout the analytic part, $dt$ is ordinary length measure on the circle.
We use the maximum of the supremum norms of all derivatives through
order $k$, including the function itself, for the $C^k$ norm.
Constants $C,C_j$ may change from line to line and are independent
of $T$, $X$ and the small parameters. We write $\|\mu\|_{\Var}$
for the mass of the variation measure $|\mu|$ of a countably
additive $X$-valued Borel measure $\mu$ of finite variation. For
a continuous $X^*$-valued function $U$ write
$\pair{U}{\mu}=\int U\,d\mu$ using uniform approximation by simple
functions. Then
$|\pair{U}{\mu}|\le\int\|U\|\,d|\mu|$.
All bounded scalar Borel functions can also be integrated against
$\mu$, with values in $X$.

\section{Gaussian variation and signed displacements}\label{sec:gaussian}

\noindent Let $H_u$ be convolution with the periodization $k_u$ of
$(4\pi u)^{-1/2}\exp(-v^2/(4u))$ for $u>0$, and let $H_0=I$.
The Gaussian integral gives the semigroup law and positivity.
The heat equation gives $\partial_u k_u=\Delta k_u$ where
$\Delta=\partial_t^2$. By dilation on the real line followed by
periodization,
\begin{equation}\label{ga:kernel}
   \|\partial_t^j k_u\|_1\le C_j u^{-j/2}
                                \qquad (0\le j\le6).
\end{equation}
Indeed each derivative of the unit-time Gaussian is a polynomial
times that Gaussian. Heat acts on measures by transposition, so
$H_u\mu$ for $u>0$ has continuous density
$t\mapsto\int k_u(t-z)\,d\mu(z)$. We also denote this density
by $H_u\mu$.

Fix $\delta>0$ and define the linear map $R$ and the seminorm $J$
on vector measures on $\T$ by
\begin{align}
 W&=L^1((0,1)\times\T;X),\qquad
 (R\mu)(u,t)=\delta u\,\partial_u H_u\mu(t),\notag\\
 J(\mu)&=\|R\mu\|_W
       =\delta\int_0^1 u\|\partial_u H_u\mu\|_1\,du .
                                             \label{ga:J}
\end{align}
These are Bochner integrals. Continuity on compact subintervals
of $(0,1)$ gives strong measurability and \eqref{ga:kernel} gives
$J(\mu)\le C\delta\|\mu\|_{\Var}$. In particular the part
of the integral over $0<u<a\le1$ is bounded by
$C\delta a\|\mu\|_{\Var}$.

For $0<r<1$ put $K=\T\times[-r,r]$. On continuous scalar or
Banach-valued functions define a signed average by
\begin{equation}\label{ga:displace}
 (La)(t,s)=L_sa(t)=\int_\R (2-y^2)\varphi(y)\,
                         a(t+s(1+y))\,dy ,
\end{equation}
where $\varphi$ is the standard Gaussian density. This gives
a continuous function on $K$, of supremum norm at most
$C\|a\|_\infty$. The signed measure
$d\sigma(y)=(2-y^2)\varphi(y)\,dy$ satisfies
\begin{equation}\label{ga:mom}
 \int d\sigma=1,\qquad \int (1+y)\,d\sigma(y)=1,\qquad
                         \int (1+y)^2\,d\sigma(y)=0.
\end{equation}
Indeed the odd moments vanish, and the second and fourth moments of the standard Gaussian
are one and three. Moreover $L_0=I$ and for $s\ne0$, $v=s^2$,
\begin{equation}\label{ga:formula}
       L_s a(t)=[(I-v\Delta)H_{v/2}a](t+s).
\end{equation}
This follows by differentiating the Gaussian kernel twice,
using $\varphi''(y)=(y^2-1)\varphi(y)$. The same calculation with
the opposite sign gives, for $v>0$,
\[
 [(I+v\Delta)H_{v/2}a](t)
       =\int_\R y^2\varphi(y)\,a(t+\sqrt v\,y)\,dy .
\]
Since $y^2\varphi(y)\,dy$ is a probability measure,
$(I+v\Delta)H_{v/2}$ is a contraction in the supremum norm.
This is the bound we need for the derivative along the transport
paths in Section~\ref{sec:transport}.

For a vector measure
$\nu$ on $K$ define the vector measure $A\nu$ on $\T$ by
\[
 (A\nu)(E)=\int_K\left(\int_\R 1_E(t+s(1+y))\,d\sigma(y)\right)
                                                    d\nu(t,s).
\]
Dominated convergence gives countable additivity and summing over
partitions gives $\|A\nu\|_{\Var}\le C\|\nu\|_{\Var}$.
By simple approximation
$\pair{a}{A\nu}=\pair{La}{\nu}$ for continuous $X^*$-valued $a$,
and similarly for scalar tests.

\section{A maximization problem on the cylinder}\label{sec:optimization}

The construction in this and the next two sections works for any nonzero
curve $F\in C^2(\T;X^*)$. We return to the angular parametrization in
Section~\ref{sec:recovery}. Fix $b>\norm{F''}_\infty$.
We charge for displacement in proportion to $s^2$ and measure regularity
through the image under $A$. The displacement cost will force positive
mass on the central circle, while regularity of the image will provide a
density for the restriction to that circle.

Let $\nu$ range over all $X$-valued measures on $K$
with $\norm{\nu}_{\Var}\le 1$. Set
\begin{equation}\label{ga:cost}
  D(\nu)=b\int_K \frac{s^2}{2}\,d\abs{\nu}(t,s),\qquad
  \Psi(\nu)=D(\nu)+J(A\nu).
\end{equation}
Both functions are convex by the triangle inequality for variation on every
Borel subset and the definition of $J$.

\begin{lemma}\label{ga:bp}
For $0<\eta<1$ there are $G\in C^2(\T;X^*)$ and $B\in C^1(K;X^*)$
with
\[
  \norm{G-F}_{C^2}+\norm{B}_{C^1}<\eta
\]
such that the functional
\begin{equation}\label{ga:objective}
  \Phi(\nu)=\pair{LG+s^2B}{\nu}-\Psi(\nu)
\end{equation}
has a maximizer on the indicated ball of measures.
\end{lemma}

\begin{proof}
The term $s^2B$ allows us to recover every moment on $K$ without
changing the first-order data of $LG$ on the axis.

Choose a finite sum $F_0$ of smooth scalar functions times vectors of
$X^*$ with $\norm{F_0-F}_{C^2}<\eta/2$.
Indeed, $H_uF\to F$ in $C^2$ as $u\downarrow0$, since heat
commutes with differentiation and converges uniformly on each of
$F,F',F''$. For fixed $u>0$, Riemann sums for
$\int_{\T} k_u(t-z)F(z)\,dz$ converge in $C^2$, by joint
continuity of the integrand and its first two derivatives in $t$.

Choose a countable family of $C^2$ scalar functions on $\T$
with dense span in $C(\T)$, including the scalar factors of $F_0$,
and normalize its nonzero entries to have $C^2$ norm one. Choose a countable family of $C^1$
scalar functions on $K$ with dense span in $C(K)$, normalized in $C^1$.
Such families exist by Stone--Weierstrass using polynomials in
$\cos t,\sin t,s$. Form a single enumeration $(h_j)_{j\ge 1}$ of the
two families after applying $L$ to the first and multiplying the second
by $s^2$. Write $h_j=La_j$ for $j\in I_1$ and $h_j=s^2\psi_j$
for $j\in I_2$, where $I_1,I_2$ partition the indices.

Their span is dense in $C(K)$. Indeed, for $h\in C(K)$ first subtract
$L(h(\cdot,0))$, which belongs to the closed span of the first family.
The remainder $w$ vanishes on $s=0$, so $s^2w/(s^2+\rho)$ converges
uniformly to $w$ as $\rho\downarrow 0$. To see this, use that $w$
is uniformly small near the axis and that $s^2/(s^2+\rho)$ converges
uniformly to one away from it. For fixed $\rho>0$, approximate
$w/(s^2+\rho)$ by linear combinations of the $\psi_j$.

Fix $Z>\sup_{\norm{\nu}_{\Var}\le 1}\Psi(\nu)$, which is possible by
the bounds on $A$ and $J$. Consider the truncated epigraph consisting
of the points
\[
  \left(\left(2^{-j}\int_K h_j\,d\nu\right)_{j\ge 1},z\right),
  \qquad \norm{\nu}_{\Var}\le 1,\quad \Psi(\nu)\le z\le Z,
\]
in the real Banach space $\ell^1(X)\oplus_1\R$.
This set is nonempty, convex and bounded.

To check closedness, consider a convergent sequence of such points
associated with $(\nu_i,z_i)$. Since $K$ is compact and metrizable,
we may pass to a subsequence on which the positive measures $\abs{\nu_i}$
converge weakly to a measure $\lambda$ of mass at most one.
For every $h\in C(K)$ the moments $\int_K h\,d\nu_i$ converge
in $X$, by density and the common variation bound.
Their limit $V(h)$ satisfies
$\norm{V(h)}\le\int_K\abs{h}\,d\lambda$.
By density of continuous functions for a finite regular measure,
$V$ extends to a contraction from $L^1(\lambda)$ to $X$.
For disjoint Borel sets the sum of their indicators converges in
$L^1(\lambda)$ to the indicator of their union. Applying $V$
shows that $\nu(E)=V(\mathbf{1}_E)$ defines a countably additive
vector measure. Summing $\norm{\nu(E_i)}\le\lambda(E_i)$ over Borel
partitions of $E$ gives $\abs{\nu}\le\lambda$. By simple approximation,
$\int_K h\,d\nu=V(h)$ for $h\in C(K)$, as required.
In particular,
\[
  D(\nu)\le b\int_K (s^2/2)\,d\lambda=\lim_i D(\nu_i).
\]

For fixed $u>0$ and $w\in\T$, the value $(RA\nu_i)(u,w)$ is the
integral against $\nu_i$ of the continuous scalar function
\[
  (t,s)\longmapsto \delta u\,L_s[\Delta k_u(w-\cdot)](t).
\]
It therefore converges in norm to $(RA\nu)(u,w)$.
On $a\le u\le 1$ for any $a>0$ these functions are bounded uniformly
in $i$, so convergence holds in $L^1$ there. The bound after
\eqref{ga:J} controls the omitted part uniformly by $C\delta a$.
Thus $J(A\nu_i)\to J(A\nu)$, and the limit height is admissible.

By the choice of the first family, the functional taking the value
$\pair{LF_0}{\nu}-z$ uses only finitely many coordinates. By
Bishop--Phelps it admits arbitrarily close linear approximants attaining
their supremum on this closed bounded convex set.
Normalize the last coefficient to $-1$ by division by its absolute
value, close to one. The other coefficients still differ from the original
ones by an arbitrarily small amount uniformly in $j$, since
$\ell^1(X)^*=\ell^\infty(X^*)$. Writing $x_j^*$ for these differences,
set
\[
  G=F_0+\sum_{j\in I_1}2^{-j}a_jx_j^*,\qquad
  B=\sum_{j\in I_2}2^{-j}\psi_jx_j^* .
\]
The series converge in $C^2$ and $C^1$, respectively, with
$\norm{G-F_0}_{C^2}+\norm{B}_{C^1}\le\sup_j\norm{x_j^*}<\eta/2$
for a sufficiently close approximant. Thus
$\norm{G-F}_{C^2}+\norm{B}_{C^1}<\eta$. The normalized functional now takes
the value $\pair{LG+s^2B}{\nu}-z$. At a maximizing point the height
must be $\Psi(\nu)$, which proves the lemma.
\end{proof}

\section{Transport and variation in heat time}\label{sec:transport}

For a time $h\ge0$ set
\[
 s_h=\operatorname{sgn}(s)\sqrt{(s^2-2h)_+},\qquad
 t_h=t+s-s_h,\qquad q_h=(h-s^2/2)_+ .
\]
Until time $s^2/2$ the point moves towards $s=0$, keeping $t+s$ fixed.
After reaching the axis, it diffuses there by the ordinary
heat kernel. Thus the action on functions on $K$ is
\[
         U_h a(t,s)=H_{q_h}[a(\cdot,s_h)](t_h).
\]
This is a probability kernel, including when $s=0$. Define
$\nu^h(E)=\int_K U_h1_E\,d\nu$. It is countably additive by
dominated convergence. Positivity gives
$|\nu^h|(E)\le\int_K U_h1_E\,d|\nu|$ by summing over partitions
of $E$. In particular $\nu^h$ is admissible and, since $s_h^2=(s^2-2h)_+$,
\begin{equation}\label{ga:gaincost}
 D(\nu)-D(\nu^h)\ge b\int_K \min(h,s^2/2)\,d|\nu|.
\end{equation}
For any continuous test $a$, scalar or $X^*$-valued, integration
against $\nu^h$ amounts to testing $U_ha$ against $\nu$.

\begin{lemma}\label{ga:move}
For any admissible $\nu$ write $m=A\nu$ and $m^h=A\nu^h$.
Then
\[
                  J(m^h-H_hm)\le C\delta h.
\]
\end{lemma}
\begin{proof}
Before hitting the axis the derivative of a function along a path
is $(\partial_t-\partial_s)/s$ at the current point. For $s\ne0$
put $v=s^2$. Differentiating \eqref{ga:formula} gives
\begin{align}
 \frac{\partial_t-\partial_s}{s}L_s a(t)
   &=[(I+v\Delta)\Delta H_{v/2}a](t+s)\notag\\
   &= L_s\Delta a(t)+E_s a(t),\qquad
     E_s a(t)=2v[\Delta^2 H_{v/2}a](t+s).
                                             \label{ga:generator}
\end{align}
Indeed the derivatives of the translation cancel, and what
remains is $-2\partial_v[(I-v\Delta)H_{v/2}]$. Set $E_0=0$.
For smooth scalar $a$ differentiate
$U_\theta L(H_{h-\theta}a)(t,s)$ over $0\le\theta\le h$.
Before hitting, the derivative in heat time cancels the $L_{s_\theta}\Delta$ term in
\eqref{ga:generator}. After hitting, the expression is constant
by the semigroup law. The two parts meet continuously, with
the error tending to zero on approach to the axis since $a$ is
smooth. Thus
\begin{equation}\label{ga:duhamel}
 U_h La(t,s)-L(H_ha)(t,s)
       =\int_0^h (E_{s_\theta}H_{h-\theta}a)(t_\theta)\,d\theta .
\end{equation}

Apply this identity first to $a(z)=\Delta k_u(w-z)$ with $u>0$,
and integrate against $d\nu(t,s)$. On the left this gives
$\partial_u H_u(m^h-H_hm)(w)$. For fixed $\theta,t,s$ put
$v=s_\theta^2$. The integrand on the right is zero if $v=0$.
For $v>0$ it is, as a function of $w$, a translate of
$2v\Delta^3 k_{u+h-\theta+v/2}$. By \eqref{ga:kernel} its
$L^1(dw)$ norm is at most $C v(u+v/2)^{-3}$. The crucial bound is
\[
       \int_0^1\frac{u v}{(u+v/2)^3}\,du
         =\left[\frac{u^2}{(u+v/2)^2}\right]_{0}^{1}=\frac{1}{(1+v/2)^2}\le1
                                                   \qquad(v>0).
\]
Use the variation bound for $\nu$ and Tonelli on the nonnegative
majorants. Integrating first in $w,u$ as above and then in
$\theta$ and against $|\nu|$ gives $J(m^h-H_hm)\le C\delta h$.
\end{proof}

\begin{proposition}\label{ga:mass}
Let $\nu$ maximize \eqref{ga:objective} and let $m=A\nu$. Then
\begin{equation}\label{ga:energy}
  b\abs{\nu}\{s\ne 0\}+\delta\int_0^1\norm{\partial_u H_um}_1\,du
    \le \norm{F''}_\infty+C(\eta+\delta).
\end{equation}
The measure $\nu_0$ on $\T$ given by
$\nu_0(E)=\nu(E\times\{0\})$ has a Bochner density in $X$ with
respect to length measure.
\end{proposition}

\begin{proof}
Before hitting the axis, the derivative of $LG$ along a path,
evaluated at its current point $(t,s)$, is
\[
  \big[(I+v\Delta)H_{v/2}G''\big](t+s),\qquad v=s^2.
\]
This follows from the first line of \eqref{ga:generator}, since convolution
commutes with the two derivatives of $G$. The probability average
after \eqref{ga:formula} bounds its norm by $\norm{G''}_\infty$.
After hitting, the derivative is $H_{q_h}G''(t+s)$, with the same
bound. Thus the contribution of $LG$ to the derivative is at most
$\norm{F''}_\infty+\eta$ throughout.
The term $s^2B$ has derivative $s(B_t-B_s)-2B$ before hitting
and stays zero after hitting. The transported functions are continuous at the hitting
time, even though the derivative of the second term may jump there. Integrating the derivative bounds gives
\[
  \norm{U_h(LG+s^2B)-(LG+s^2B)}_\infty\le (\norm{F''}_\infty+C\eta)h.
\]
Writing $U=LG+s^2B$, optimality against $\nu^h$ gives
\[
  D(\nu)-D(\nu^h)+J(m)-J(m^h)\le\pair{U-U_hU}{\nu}.
\]
Use $J(m^h)\le J(H_hm)+J(m^h-H_hm)$, \eqref{ga:gaincost} and
Lemma~\ref{ga:move} to obtain
\begin{equation}\label{ga:beforelim}
  b\int_K\min(h,s^2/2)\,d\abs{\nu}+J(m)-J(H_hm)
     \le h\big(\norm{F''}_\infty+C(\eta+\delta)\big).
\end{equation}

Let $N(u)=\norm{\partial_u H_um}_1$. For $0<h<1$ the semigroup
law and a change of variable give
\[
  \frac{J(m)-J(H_hm)}{\delta}
    =\int_0^1\min(u,h)N(u)\,du-\int_1^{1+h}(u-h)N(u)\,du.
\]
The last integral is at most $Ch$ by \eqref{ga:kernel} and the uniform
variation bound on $m$. After division of \eqref{ga:beforelim} by $h$
we can therefore absorb this term into $C\delta$ on the right.
As $h\downarrow 0$, the factors $\min(1,s^2/(2h))$ and
$\min(1,u/h)$ increase to $\mathbf{1}_{\{s\ne 0\}}$ and $1$
for $u>0$, respectively. Monotone convergence proves \eqref{ga:energy}.

For $0<u_1<u_2$, the fundamental theorem of calculus away from zero gives
\[
  \norm{H_{u_2}m-H_{u_1}m}_{L^1(\T;X)}
    \le\int_{u_1}^{u_2} N(u)\,du .
\]
The absence of the weight $u$ in \eqref{ga:energy} now implies that
$H_um$ converges in $L^1(\T;X)$ as $u\downarrow 0$.
Its limit represents $m$ since $H_ua\to a$ uniformly on continuous
scalar tests $a$. Equality on continuous tests determines vector
measures by scalarization.

For $a_0>0$, the image under $A$ of the restriction of $\nu$ to
$\abs{s}\ge a_0$ has continuous density
\[
  w\longmapsto \int_{\abs{s}\ge a_0}
    \big[(I-s^2\Delta)k_{s^2/2}\big](w-t-s)\,d\nu(t,s).
\]
Indeed, the kernel in \eqref{ga:formula} is jointly continuous on this
compact set times the circle. As $a_0\downarrow 0$, these images
converge in variation to the image of the restriction to $s\ne 0$,
with error bounded by $C\abs{\nu}\{0<\abs{s}<a_0\}$.
Measures with a Bochner density form a closed subspace for variation,
since their variation norm equals the $L^1$ norm of the density,
first for simple functions and then by approximation.
Subtracting this part from $m$ leaves $\nu_0$, by $L_0=I$.
\end{proof}

\section{A supporting functional and a tangent estimate}\label{sec:separator}

Fix a maximizer $\nu$ and write $M=\Phi(\nu)$. For a competing
measure $\mu$ put
$\Lambda(\mu)=\pair{LG+s^2B}{\mu}-D(\mu)$.
\begin{lemma}\label{ga:support}
There is $p\in C^1(\T;X^*)$ with
\begin{equation}\label{ga:pest}
  \|p\|_{C^1}\le C\delta,\qquad
  \|L_s p-p-sp'\|_\infty\le C\delta s^2\qquad(|s|\le r)
\end{equation}
such that $P=G-p$ satisfies
\begin{align}
     \|L_sP(t)+s^2B(t,s)\|&\le M+bs^2/2\quad ((t,s)\in K),
                                                \label{ga:point}\\
     \pair{LP+s^2B}{\nu}-D(\nu)&=M.              \label{ga:equality}
\end{align}
\end{lemma}
\begin{proof}
In $W\times\R$ the two convex sets
\[
  \{(RA\mu,z):\ \|\mu\|_{\Var}\le1,\ z\le\Lambda(\mu)\}
      \quad\text{and}\quad
  \{(w,z):\ z>M+\|w\|_W\}
\]
are disjoint by maximality. The first is convex by concavity of
$\Lambda$. The second is open. By Hahn--Banach separate them with
a nonzero functional whose supremum on the first does not exceed
its infimum on the second. The coefficient of $z$ is positive,
since the second set is unbounded above in $z$ and projects onto
all of $W$. Normalize the functional to $z-\ell(w)$. The infimum
on the second set must be finite, so $\|\ell\|\le1$ and the
infimum is $M$. Thus
\[
        \Lambda(\mu)-\ell(RA\mu)\le M .
\]
For $\mu=\nu$ the left side is at least $\Phi(\nu)=M$, giving
equality.

We now represent the restriction of $\ell$ to the range of $R$
by a curve. This avoids any hypothesis on representation of the full
dual of $L^1((0,1)\times\T;X)$. For $t\in\T$ and $x\in X$ put
\[
      p(t)x=\ell(R(x\delta_t))
          =\ell\big((u,w)\mapsto\delta u\,\Delta k_u(w-t)x\big),
\]
where $\delta_t$ is the unit mass. If $I\subset(0,1)$ is an
interval, let $p_I$ denote the same expression with the input
of $\ell$ restricted to $u\in I$ and set equal to zero elsewhere.
For $I$ bounded away from zero differentiation in $t$ and
\eqref{ga:kernel} give
\begin{equation}\label{ga:der}
   \|p_I^{(j)}\|_\infty\le C_j\delta\int_I u^{-j/2}\,du
                             \qquad (0\le j\le 3).
\end{equation}
The differentiation is valid in the norm of $X^*$ since the kernel
difference quotients converge in $W$ uniformly for $x\in B_X$.
For $j=0,1$ the bound extends to all intervals by uniform
convergence, giving the first part of \eqref{ga:pest}.
For every vector measure $m'$ on the circle we have
\[
          \ell(Rm')=\pair{p}{m'} .
\]
To check this, first restrict to $u\ge a>0$. Approximate
$\Delta k_u(w-t)$ uniformly there by functions constant in $t$
on each cell of a finite partition of the circle, using joint
continuity up to $u=1$. The identity for each approximant follows
by linearity, and uniform convergence suffices by the variation
bound on $m'$. The omitted parts on both sides are bounded by
$C\delta a\|m'\|_{\Var}$, which proves the identity.

A direct use of \eqref{ga:der} with $j=2$ would give a divergent
integral at zero. For $s\ne0$ split $p$ at $u=s^2$. On the interval $0<u<s^2$,
\eqref{ga:der} bounds the norms of the partial function and its
derivative by $C\delta s^2$ and $C\delta |s|$, respectively.
Thus its contribution to the remainder in \eqref{ga:pest}
is at most $C\delta s^2$. On $s^2\le u<1$ the third derivative
has norm at most $C\delta/|s|$. By Taylor's formula and the
three moments \eqref{ga:mom}, for every $C^3$ curve $a$ we have
\[
       \|L_s a-a-sa'\|_\infty\le C |s|^3\|a'''\|_\infty .
\]
Applied to the latter part, this proves the remaining bound in
\eqref{ga:pest}. The case $s=0$ is immediate.

By the transposition identity for $A$, the separating inequality reads
$\pair{LP+s^2 B}{\mu}-D(\mu)\le M$
with equality for $\nu$. Testing on $x\delta_{(t,s)}$ for
$x\in S_X$ proves \eqref{ga:point}, and equality at $\nu$ gives
\eqref{ga:equality}.
\end{proof}

Set $\gamma=\eta+\delta$. By Lemmas~\ref{ga:bp} and~\ref{ga:support},
$\norm{P-F}_{C^1}\le C\gamma$. Choose $\gamma$ sufficiently small that
\begin{equation}\label{ga:small}
 \norm{F''}_\infty+C\gamma<b,\qquad
 C\gamma<\norm{F}_\infty/2,
\end{equation}
taking $C$ at least as large as the constant in \eqref{ga:energy}.
At $s=0$, \eqref{ga:point} gives $M\ge\norm{P}_\infty>0$.
Integrating \eqref{ga:point} and using \eqref{ga:equality} gives
$M\le M\norm{\nu}_{\Var}\le M$. Thus $\norm{\nu}_{\Var}=1$.
The deficit
\[
 E\longmapsto
 \int_E (M+bs^2/2)\,d\abs{\nu}
       -\pair{LP+s^2B}{\nu|_E}
\]
is a nonnegative measure of total mass zero. Hence equality holds on
every Borel set. In particular, \eqref{ga:energy} and \eqref{ga:small} give
$\abs{\nu}\{s=0\}>0$. The restriction of $\abs{\nu}$ to the axis
identifies with $\abs{\nu_0}$. Writing $z$ for the Bochner density of
$\nu_0$ from Proposition~\ref{ga:mass}, we obtain
\[
 M\int_\T\norm{z(t)}\,dt
     =\int_\T P(t)z(t)\,dt,\qquad
 \int_\T\norm{z(t)}\,dt>0.
\]
Since $\norm{P(t)}\le M$, we have $P(t)z(t)=M\norm{z(t)}$ almost
everywhere. On a measurable set of positive length we may therefore
take $x_t=z(t)/\norm{z(t)}\in S_X$ to obtain
\begin{equation}\label{ga:hit}
 P(t)x_t=\norm{P(t)}=\norm{P}_\infty=M.
\end{equation}

\section{Approximation of curves and recovery of the operator}\label{sec:recovery}

The radius in the next estimate can be fixed before the accuracy of
the approximation is specified. This order of choices will allow us
to control directions away from a point of contact.

\begin{proposition}\label{ga:curves}
Let $X$ be a real Banach space, let $F\in C^2(\T;X^*)$ be nonzero,
and let $B_0>\norm{F''}_\infty$. There exists $r\in(0,1)$ such that
for every $\zeta>0$ there is a curve $P\in C^1(\T;X^*)$ with
$\norm{P-F}_{C^1}<\zeta$ and
\begin{equation}\label{ga:local}
 \norm{P(t)+sP'(t)}\le\norm{P}_\infty+B_0s^2/2
 \qquad(t\in\T,\ \abs{s}\le r).
\end{equation}
There is a measurable set $E\subset\T$ of positive length such that
for every $t\in E$ there exists
$x_t\in S_X$ with $P(t)x_t=\norm{P}_\infty$.
\end{proposition}

\begin{proof}
Choose $\norm{F''}_\infty<b<B_0$. Define the modulus of continuity
$\omega(h)=\sup_{t\in\T,\,\abs{v}\le h}\norm{F''(t+v)-F''(t)}$.
Taylor's integral formula and \eqref{ga:mom} give, for $\abs{s}\le r$,
\[
 \norm{L_sF-F-sF'}_\infty\le s^2\rho(r),\qquad
 \rho(r)=\tfrac12\int_\R (1+y)^2
        \omega(r\abs{1+y})\,d\abs{\sigma}(y).
\]
Indeed the second-order term at $t$ integrates to zero, and the
remainder for an increment $h$ is bounded by $h^2\omega(\abs{h})/2$.
Dominated convergence gives $\rho(r)\to0$ as $r\downarrow0$.
Fix $r\in(0,1)$ so that $b/2+\rho(r)<B_0/2$.

Apply the construction of Sections~\ref{sec:optimization}--\ref{sec:separator} with these $b$ and $r$.
For $G-F$ the first-order Taylor remainder and
$\norm{G-F}_{C^2}<\eta$ give
\[
 \norm{L_s(G-F)-(G-F)-s(G-F)'}_\infty\le C\eta s^2.
\]
Combining these two estimates with \eqref{ga:pest} and \eqref{ga:point}
for $P=G-p$ yields
\[
 \norm{P(t)+sP'(t)}
 \le M+\big(b/2+\rho(r)+C\gamma\big)s^2
 \qquad(t\in\T,\ \abs{s}\le r).
\]
Take $\eta,\delta>0$ so small that \eqref{ga:small} holds,
$C\gamma<\zeta$ and $b/2+\rho(r)+C\gamma<B_0/2$, increasing $C$
if necessary. Then $\norm{P-F}_{C^1}<\zeta$, and \eqref{ga:hit}
gives $M=\norm{P}_\infty$ and the asserted norm attainment.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ga:main}]
By the reductions in Section~\ref{sec:euclidean}, take $T=(f,g)$ of rank two with
$\norm{T}=1$. For $F(t)=f\cos t+g\sin t$ we have
$\norm{F}_\infty=\norm{F'}_\infty=\norm{F''}_\infty=1$.
Choose $0<\alpha<1$ with $1-\alpha<\eps/2$ and then
$1<B_0<B_1<\alpha^{-2}$. Take $r$ from
Proposition~\ref{ga:curves} for $F$ and $B_0$, decreasing it so that
\[
 \alpha^2 B_1+\alpha^4 B_1^2r^2/4\le1.
\]
Now choose $0<\zeta<1/2$ so small that
\[
 \frac{B_0}{1-\zeta}\le B_1,\qquad
 8\zeta<\min\left\{\frac{\eps}{2},
      1-\sqrt{1-\frac{(1-\alpha^2)r^2}{1+r^2}}\right\}.
\]
Take $P$ from the proposition and choose $t_0\in\T$, $x_0\in S_X$
with $P(t_0)x_0=M=\norm{P}_\infty$. Set
$a=P(t_0)/M$ and $d=P'(t_0)/M$. Since $\abs{M-1}<\zeta$,
\begin{equation}\label{ga:close}
 \norm{a-F(t_0)}+\norm{d-F'(t_0)}
 \le\frac{4\zeta}{1-\zeta}<8\zeta.
\end{equation}
For $\abs{s}\le r$, applying \eqref{ga:local} at $\alpha s$ gives
\[
 \norm{a+\alpha s d}^2
 \le (1+\alpha^2 B_1s^2/2)^2\le1+s^2.
\]
If $u^2+v^2=1$ and $\abs{v}\le r\abs{u}$, taking $s=v/u$ gives
$\norm{ua+v\alpha d}\le1$. Otherwise $v^2>r^2/(1+r^2)$.
Since $F(t_0),F'(t_0)$ are the rows of an orthogonal rotation of $T$,
\eqref{ga:close} gives
\[
 \norm{ua+v\alpha d}
 \le\norm{uF(t_0)+v\alpha F'(t_0)}+8\zeta
 \le\sqrt{1-(1-\alpha^2)v^2}+8\zeta\le1.
\]
Thus $(a,\alpha d)$ is a contraction and attains norm one at $x_0$
because $a(x_0)=1$. Undoing the rotation gives $S$ with
$\norm{S-T}\le8\zeta+1-\alpha<\eps$. Taking a smaller
tolerance if necessary preserves the range as explained in Section~\ref{sec:euclidean}.
\end{proof}

\section{A contact on the target plane}\label{sec:contact}

The following lemma supplies the geometry for the transfer to arbitrary
plane norms. Write $|\cdot|$ for an auxiliary Euclidean length. By a
second-order expansion at a point we mean a polynomial approximation
of degree at most two with remainder $o(|h|^2)$ in the increment $h$.
We require no regularity on a whole neighborhood of the point.

\begin{lemma}\label{contact}
Let $N$ be a norm on $\R^2$ and let $C$ be a convex body centrally
symmetric about zero with $\max_C N=1$. For linear isomorphisms $D$
arbitrarily close to the identity, one can find $y\in C$ and $\omega=Dy$
with the following properties.
\begin{enumerate}
\item $\max_{u\in C}N(Du)=1$, with equality precisely at $u=\pm y$.
\item $N$ has a second-order expansion at $\omega$.
\item With $\nu=N'(\omega)$ and $P=I-\omega\otimes\nu$, one has
\[
  N(Du)\le 1-c|PDu|^2 \qquad (u\in C)
\]
for some $c>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $y_0$ of largest Euclidean length among the points $u\in C$ with
$N(u)=1$. Use coordinates with $y_0=(1,0)$ and second basis vector
perpendicular to $y_0$. The first coordinate
$\varphi(u)=\langle u,y_0\rangle/|y_0|^2$ has modulus at most one on
these contact points, with equality only at $\pm y_0$.

\smallskip
\noindent\emph{A strict inequality for changes of slope.}
For a constant $K>0$ to be chosen, put
\[
 A_t=\begin{pmatrix}1&Kt\\ t&1\end{pmatrix},
 \qquad q(t,x)=\frac{x+t}{1+Ktx},
 \qquad n(z)=N(1,z).
\]
For $t,x$ near zero let
\[
 F(t,x)=\log N(A_t(1,x))=\log(1+Ktx)+\log n(q(t,x)).
\]
There are $K,a,b>0$ such that on $[-a,a]^2$ both $q_x$ and $q_t$ are
at least $1/2$, and
\begin{equation}\label{inc}
 F(t,z)-F(t,x)-F(s,z)+F(s,x)\ge b(t-s)(z-x)
 \qquad (s<t,\ x<z).
\end{equation}

To prove this, convolve $n$ with smooth probability densities supported
on shrinking intervals about zero. The approximants $n_j$ are convex,
uniformly Lipschitz and uniformly bounded below by a positive constant on
$[-1,1]$. Thus $L_j=\log n_j$ satisfies $|L_j'|\le B$ and $L_j''\ge -B$
there for some fixed $B$. For the corresponding $F_j$,
\[
 \partial_{tx}F_j
 =\frac{K}{(1+Ktx)^2}+L_j''(q)q_tq_x+L_j'(q)q_{tx}.
\]
Take $K>2B+2$. Since $q_x=q_t=1$ and $q_{tx}=0$ at the origin, the
right side is bounded below by a positive constant on a sufficiently
small square, uniformly in $j$. Shrink the square so that
$q_x,q_t\ge 1/2$, $|q|<1$, $1+Ktx>0$ and $A_t$ is invertible. Integrate
on rectangles and pass to the uniform limit to obtain
\eqref{inc}.

\smallskip
\noindent\emph{Localizing the maximizing directions.}
Write $B_\eps=I+\eps y_0\otimes\varphi$. For every
sufficiently small $\eps>0$, all maximizers of $N(B_\eps u)$
on $C$ lie in the pair of open cones $|u_2|<(a/2)|u_1|$. Indeed the
value at $y_0$ is $1+\eps$ and
\[
 N(B_\eps u)\le N(u)+\eps|\varphi(u)|.
\]
Thus every maximizer satisfies $|\varphi(u)|\ge 1$. If the assertion
failed for a sequence $\eps\downarrow0$, compactness would give
a limit point outside the cones with $N(u)=1$ and $|\varphi(u)|\ge 1$,
which is impossible. Fix such a small $\eps$. The map
$B_\eps$ reduces the modulus of the slope. By compactness and
continuity, there is an open interval $I$ about zero in $(-a,a)$ such
that for every $t\in I$ all maximizers of $N(A_t w)$ on $B_\eps C$
lie in $|w_2|<a|w_1|$.

Put $R(x)=\max\{r:r(1,x)\in B_\eps C\}$ for $|x|\le a$.
This positive continuous function is the reciprocal of the norm with
unit ball $B_\eps C$ evaluated at $(1,x)$. By symmetry, the
logarithm of the maximum at $t$ is the maximum over $|x|\le a$ of
\[
 U(t,x)=\log R(x)+F(t,x).
\]
Choose a maximizing $x(t)$ at each $t\in I$. The mixed inequality
\eqref{inc} holds unchanged for $U$, so $x(t)$ is
nondecreasing. Indeed $s<t$ and $x(t)<x(s)$ would contradict
\eqref{inc} by the two maximality inequalities.

\smallskip
\noindent\emph{A typical parameter.}
Write $q_*(t)=q(t,x(t))$. The bounds on $q_x$ and $q_t$ give
$q_*(t)-q_*(s)\ge (t-s)/2$ for $s<t$. Hence for every interval $J$,
any two points in $q_*^{-1}(J)$ are at distance at most $2|J|$.
Covering a null set by intervals of arbitrarily small total length
shows that its preimage is null, even if $q_*$ has jumps.

The monotone right derivative $n'_+$ has a finite derivative almost
everywhere. At each such point $z$, local absolute continuity of $n$
and integration of the first-order expansion of $n'_+$ give
\[
 n(z+h)=n(z)+n'_+(z)h+\tfrac12(n'_+)'(z)h^2+o(h^2).
\]
Since $x(\cdot)$ is also monotone, we can choose $t\in I$ arbitrarily
close to zero such that $n$ has this expansion at $q_*(t)$ and
$x(\cdot)$ has a finite derivative at $t$. Put $x_*=x(t)$.

There is $L\ge 1$ with $|x(t+h)-x_*|\le L|h|$ for all sufficiently
small $h$. Choose $\gamma>0$ with $\gamma L\le 1/2$ so small that
$h=\gamma(z-x_*)$ satisfies this restriction and $t+h\in I$ for every
$|z|\le a$. For $z>x_*$ put $x'=x(t+h)$. Then
$x_*\le x'\le(z+x_*)/2$, and
\begin{align*}
 U(t,x_*)-U(t,z)
 &\ge U(t,x')-U(t,z)\\
 &\ge U(t+h,x')-U(t+h,z)+bh(z-x')\\
 &\ge \tfrac12 b\gamma(z-x_*)^2.
\end{align*}
For $z<x_*$ take $h<0$ as above and use \eqref{inc} on
$[t+h,t]\times[z,x']$, where $x'=x(t+h)$. Now $x'\ge(z+x_*)/2$,
so $b(-h)(x'-z)\ge b\gamma(z-x_*)^2/2$ gives the same bound.

Let $M=\exp U(t,x_*)$, $D=M^{-1}A_tB_\eps$ and
$y=B_\eps^{-1}\bigl(R(x_*)(1,x_*)\bigr)$. The preceding bound,
localization and homogeneity show that the maximum of $N(Du)$ on $C$
is one and occurs precisely at $\pm y$. The first coordinate of
$\omega=Dy$ is positive and its slope is $q_*(t)$. The expansion of
$n$ therefore transfers to $N$ at $\omega$ by
$N(u_1,u_2)=u_1n(u_2/u_1)$ for $u_1>0$. In particular
$\nu(\omega)=1$.

Put $d=b\gamma/2$. For $u\in C$ with $B_\eps u=r(1,z)$ and
$|z|\le a$ we have
\[
 N(Du)\le e^{-d(z-x_*)^2},
 \qquad |PDu|=\frac{|r|}{M}|PA_t(0,1)|\,|z-x_*|,
\]
since $PA_t(1,x_*)=0$. As $r$ is bounded and
$1-e^{-d v^2}\ge d e^{-4da^2}v^2$ for $|v|\le2a$, these estimates give
the required margin there. On the compact subset of $C$ where
$B_\eps u$ lies outside the open cones, $1-N(Du)$ has a
positive minimum and $|PDu|$ is bounded. Decreasing $c$ if necessary
gives the margin on all of $C$. Taking $\eps$ small and then
$t$ small makes $M$ close to one and $D$ close to the identity.
\end{proof}

\section{The slab cut}\label{sec:slab}

\begin{theorem}\label{transfer}
Let $X$ be a nonzero real Banach space. Assume that for every $h\in X^*$,
norm-attaining operators from $(X,\max\{\|\cdot\|_X,|h(\cdot)|\})$
into $\ell_2^2$ are dense in operator norm. Then every bounded operator
of rank at most two from $X$ to any real normed space is approximable
by norm-attaining operators with the same range, in the original norm
of $X$.
\end{theorem}

\begin{proof}
Rank zero is immediate, and rank one follows from the scalar
Bishop--Phelps theorem applied in the original domain. For rank two
normalize the operator $T$ to norm one and identify its range with
$(\R^2,N)$. Then $C=\overline{T(B_X)}$ is a centrally symmetric convex
body with $\max_C N=1$. It has nonempty interior since a basis of the
range can be lifted to $X$ by $T$. Apply Lemma~\ref{contact} and
choose a Euclidean unit vector $e\in\ker\nu$. Write
\[
 DTx=f(x)\omega+v(x)e.
\]
The functional $\nu$ supports the unit ball of $N$ at $\omega$.
Thus $f=\nu DT$ has norm at most one, and a sequence of images in
$T(B_X)$ approaching $y$ shows that $\|f\|=1$.

As $\nu(e)=0$, the expansion at $\omega$ gives
$N(\omega+se)^2=1+Qs^2+s^2\eta(s)$ with $\eta(0)=0$ and
$\eta(s)\to0$ as $s\to0$. Here $Q\ge0$ since
$N(\omega+se)\ge\nu(\omega+se)=1$. By homogeneity, for either sign
of $u\ne0$ and $|w/u|$ small,
\begin{equation}\label{quad}
 N(u\omega+we)^2=u^2+Qw^2+w^2\eta(w/u).
\end{equation}
For $x\in B_X$ write $u=f(x)$ and $w=v(x)$. The margin in
Lemma~\ref{contact} gives $|u|\le N(DTx)\le1-cw^2$. Thus
$w\to0$ as $|u|\to1$, and we can choose $\rho\in(0,1)$ so that
$|\eta(w/u)|\le c/2$ whenever $|u|\ge1-\rho$. Combining
$N(DTx)^2\le N(DTx)\le1-cw^2$ with \eqref{quad} gives
\[
 u^2+(Q+c/2)w^2\le1 \qquad (|u|\ge1-\rho).
\]

Put $a=\sqrt{Q+c/4}$ and choose $\lambda>0$ so small that
$(1-\rho)^2+a^2\lambda^2<1$. Let $Z$ be $X$ with the norm
$\|x\|_Z=\max\{\|x\|_X,|v(x)|/\lambda\}$. On its unit ball
$B_Z=B_X\cap\{x:|v(x)|\le\lambda\}$, the map $A=(f,av)$ satisfies
\[
 \|Ax\|_2^2\le
 \begin{cases}
 1-(c/4)v(x)^2, & |f(x)|\ge1-\rho,\\
 (1-\rho)^2+a^2\lambda^2, & |f(x)|<1-\rho.
 \end{cases}
\]
Every sequence in $B_X$ with $f(x)\to1$ eventually belongs to $B_Z$,
so $\|A\|=1$ on $Z$. Conversely, along any sequence in $B_Z$ with
$\|Ax\|_2\to1$, these estimates force $v(x)\to0$ and $|f(x)|\to1$.
Hence $\overline{A(B_Z)}$ meets the unit circle precisely at
$(\pm1,0)$.

Use the hypothesis with $h=v/\lambda$ to obtain norm-attaining
operators $A_i$ converging to $A$ on $Z$. Normalize them to norm one
and take $x_i\in S_Z$ with $\|A_i x_i\|_2=1$. Since
$\|A_i x_i-Ax_i\|_2\to0$, we may replace $x_i$ by $-x_i$ when
necessary so that $A_i x_i\to(1,0)$. Composing with rotations tending
to the identity gives pairs $(f_i,g_i)$ with
\[
 f_i^2+g_i^2\le1\ \text{on }B_Z,\qquad
 (f_i(x_i),g_i(x_i))=(1,0),\qquad
 (f_i,g_i)\longrightarrow (f,av).
\]
Convergence is uniform also on $B_X$ since the two norms are equivalent.

Set $S_i=f_i\omega+(g_i/a)e$, so $S_i\to DT$ and $S_i x_i=\omega$.
If $N(S_i z_i)>1$ on a subsequence for $z_i\in B_X$, pass to a
further subsequence with $Tz_i\to u\in C$. Then $N(Du)\ge1$, forcing
$u=\pm y$. In particular $v(z_i)\to0$, so $z_i\in B_Z$ eventually.
Also $|f_i(z_i)|\to1$ and $w_i=g_i(z_i)/a\to0$. For large $i$ we
have $|\eta(w_i/f_i(z_i))|\le c/8$. By \eqref{quad},
\[
 N(S_i z_i)^2
 \le f_i(z_i)^2+(Q+c/8)w_i^2
 \le 1-(c/8)w_i^2\le1,
\]
a contradiction. Hence $\|S_i\|\le1$ on $X$ for all large $i$.
Since $x_i\in B_X$ and $N(S_i x_i)=1$, we have $\|x_i\|_X=1$ and
$S_i$ attains its norm on $X$. All these operators take values in
$T(X)$. Those sufficiently close to $DT$ map onto $T(X)$ by
invertibility on a fixed two-dimensional subspace. As $D$ can be
arbitrarily close to the identity, rescaling gives the assertion.
\end{proof}

In particular, density into the Euclidean plane for every real Banach
domain implies the corresponding assertion for every real normed plane.
The role of the change of norm is to exclude values away from the
two poles when applying the Euclidean estimate. Only the approximating
operators on the cut ball are needed. The quadratic margin then
controls their norm on the original ball.

\begin{proof}[Proof of Theorem~\ref{allplanes}]
For each $h\in X^*$ the norm $\max\{\|x\|_X,|h(x)|\}$ is equivalent
to the original one, so the renormed domain is a Banach space.
Theorem~\ref{ga:main} therefore supplies the density hypothesis
of Theorem~\ref{transfer}, which gives the assertion for the original
norm on $X$.
\end{proof}

Question~5(a) for real spaces of dimension at least three remains
unresolved by this argument.
Estimate~\eqref{ga:local} controls the one tangent direction to
the Euclidean circle. In higher dimensions one would need simultaneous
control in every tangent direction at a common norming vector.
Our construction also gives no bound on the distance from the norming
vector to a prescribed near-maximizer.

\section{\texorpdfstring{Property B for the complex planes $\ell_p^2(\C)$}{Property B for complex planes with the p-norm}}\label{sec:complex}

We now take $X$ to be a nonzero complex Banach space and write
$X_{\R}$ for its underlying real space. The space $\ell_2^2(\C)$ has real dimension four, and a real
perturbation need not preserve complex linearity. For the sum norm on
$\C^2$ we can encode the two coordinates as the complex-linear and
conjugate-linear parts of a single real-linear map into $\C$.

\begin{proposition}\label{complex-one}
The complex space $\ell_1^2(\C)$ has Lindenstrauss property~B.
\end{proposition}

\begin{proof}
Identify the real Euclidean plane with $\C_{\R}$ equipped with
the usual modulus. To a complex-linear operator $T=(f,g)\colon X\to\ell_1^2(\C)$
associate the real-linear operator
\[
 S_T\colon X_{\R}\longrightarrow\C_{\R},\qquad
 S_Tx=f(x)+\overline{g(x)}.
\]
For each $x\in X$ we have
\begin{equation}\label{complex-phase}
 \max_{|\lambda|=1}|S_T(\lambda x)|
 =\max_{|\lambda|=1}|\lambda f(x)+\overline{\lambda}\,\overline{g(x)}|
 =|f(x)|+|g(x)|=\|Tx\|_1 .
\end{equation}
Indeed, if $f(x)g(x)\ne0$, choose $\lambda$ with
$\lambda^2=\overline{f(x)g(x)}/|f(x)g(x)|$ to align the two
summands. If either summand vanishes, every phase works.

Taking suprema over $S_X$ gives $\|S_T\|=\|T\|$. Moreover,
if $T$ attains its norm at $x$, then $S_T$ attains its norm at
$\lambda x$ for a maximizing phase in \eqref{complex-phase}.
Conversely, if $S_T$ attains its norm at $x$, the inequality
$|S_Tx|\le\|Tx\|_1$ shows that $T$ attains its norm at $x$.

The real-linear isometry $T\mapsto S_T$ is onto. Given any bounded
real-linear $S\colon X_{\R}\to\C_{\R}$, put
\[
 f(x)=\frac{Sx-iS(ix)}{2},\qquad
 g(x)=\overline{\frac{Sx+iS(ix)}{2}}.
\]
Both functionals are bounded and real-linear. Substituting $ix$
gives $f(ix)=if(x)$ and $g(ix)=ig(x)$, so both are complex-linear.
Moreover, $S_{(f,g)}=S$. By Theorem~\ref{ga:main}, norm-attaining real-linear
operators are dense in $\mathcal L_{\R}(X_{\R},\C_{\R})$.
The inverse isometry carries this dense set onto the norm-attaining
complex-linear operators from $X$ to $\ell_1^2(\C)$.
\end{proof}

\begin{corollary}\label{complex-p}
For $1\le p\le\infty$, the complex plane $\ell_p^2(\C)$ has
Lindenstrauss property~B if and only if $p=1$ or $p=\infty$.
\end{corollary}

\begin{proof}
Proposition~\ref{complex-one} gives $p=1$. For $p=\infty$ let
$T=(f,g)$ and suppose, after interchanging coordinates if needed,
that $\|f\|=\|T\|>0$. By the complex Bishop--Phelps theorem,
approximate $f$ by norm-attaining functionals $f_j$ of the same
norm, normalizing the approximants if necessary. Then $(f_j,g)$
attains its norm and converges to $T$. The zero operator is immediate.
The complex scalar theorem follows from the real one via the
real-linear isometry $f\mapsto\operatorname{Re} f$ onto $(X_{\R})^*$,
with inverse $h\mapsto h(\cdot)-ih(i\,\cdot)$. A change of phase
shows that this isometry preserves norm attainment in both directions.

For $1<p<\infty$ apply Hughes~\cite[Corollary~9]{Hcomplex}.
In his example the domain is the complex quotient
$L^1(\mathbb T)/H^1_0$, where $H^1_0$ consists of the integrable
functions whose Fourier coefficients of index $n\le0$ vanish.
Every norm-attaining operator from this quotient into
$\ell_p^2(\C)$ has rank at most one
\cite[Corollary~2]{Hcomplex}. The operators of rank at most one
form a norm-closed set. The cosets of $1$ and $z\mapsto\bar z$ are
linearly independent, as their Fourier coefficients at $0$ and $-1$ show.
Thus no rank-two operator from this domain can be approximated by
norm-attaining operators.
\end{proof}

% Print the amsart addresses here, so that the references close the paper.
\makeatletter
\@setaddresses
\let\addresses\@empty
\makeatother
\smallskip
\noindent{\footnotesize Corresponding author: Carlos Lizama.\par}

% Before submission, both authors should check the proofs and confirm
% the tool and model information for all stages of the investigation.
\section*{AI methodology}

The authors directed the investigation and supplied mathematical material
for the arguments. OpenAI systems assisted substantially in developing
and checking the proofs, including the signed Gaussian displacements,
the heat-flow comparison, the recovery of a norming vector and the
one-parameter construction for the target norm. OpenAI Codex (GPT-6)
assisted with the literature review, the mathematical analysis of the
proofs and the preparation of the English text and \LaTeX{} source.
Its contributions to the revision include the positive Gaussian
representation in Section~\ref{sec:gaussian}, the $C^2$ formulation and
proof of Proposition~\ref{ga:curves}, and the reduction for the complex
$\ell_1^2$ plane in Section~\ref{sec:complex}. The proofs are analytic and require no numerical data or computer calculations.
The AI-assisted checks do not constitute formal verification or peer review.

\end{document}